\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Locally isomorphic cubics with prescribed Galois actions and real homotopy types}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\A}{\mathbb A}\newcommand{\F}{\mathbb F}\newcommand{\OO}{\mathcal O}\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Sym}{Sym}

\newcommand{\R}{\mathbb R}
\title[Local forms and cohomology of cubics]{Locally isomorphic cubics with prescribed Galois actions and real homotopy types}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Smooth rational factorial affine cubics isomorphic at every finite
place realize arbitrary partitions of their Galois modules at
finitely many coefficient primes. Their integral motives over
the rationals realize any refinement of the common partition.
We determine exactly which primes must be inverted for two
motives to agree. The number of integral classes agreeing at every
coefficient prime is unbounded.
We obtain reciprocal isogenies of Weil restrictions and the full
zeta function including ramified factors. Over number fields
we prescribe homology in one degree at each real place independently
of the partitions and compute the real homotopy types. For a fixed
arithmetic factor with distinct labels, agreement at surviving real
places characterizes isomorphism after extension of the integer ring.
Principal opens in cylinders independently realize all computably
enumerable integral images.
\end{abstract}
\maketitle
\tableofcontents

\section{Prescribing the coefficient primes}
A common integral model at every finite place leaves two independent
choices. We can prescribe which pairs have the same global Galois
module at each coefficient prime $\ell$. We can also prescribe
the homotopy visible at each real place. Theorem~\ref{th:main}
settles the first problem, Theorem~\ref{real:places} the second.
Corollary~\ref{cor:singlecubic} realizes both on a single cubic,
and Corollary~\ref{cor:triple} adds an arbitrary enumerable integral
image on an open in a cylinder.

\begin{theorem}\label{th:main}
Let $I$ be a finite nonempty set. At each prime $\ell$ give an equivalence relation
$\sim_\ell$ on $I$, with just one equivalence class at all but finitely many primes. There
are number fields $L_i$ of one degree $n\ge3$ and smooth affine cubic hypersurfaces
$Y_i/\Z$ with the following properties.
\begin{enumerate}
\item For every prime $p$ all $\OO_{L_i}\otimes\Z_p$ are isomorphic as algebras, and all $Y_i\otimes\Z_p$ are isomorphic as schemes. The same assertions hold over $\widehat\Z=\prod_p\Z_p$ and over $\mathbb R$. The cubics have the same Hasse--Weil zeta function and isomorphic profinite coordinate rings.
\item Put $k=2n-3$. Then
\[
 H^k_{\mathrm{\acute et}}(Y_{i,\overline\Q},\F_\ell)
 \cong H^k_{\mathrm{\acute et}}(Y_{j,\overline\Q},\F_\ell)
 \quad\text{as }G_\Q\text{-modules}\quad\Longleftrightarrow\quad i\sim_\ell j .
\]
The same assertion holds with $\Z_\ell$ coefficients. Every other positive geometric
cohomology group vanishes. The rational $\ell$-adic representations agree at every $\ell$.
\item The geometric motives of the generic fibres over $\Q$ are isomorphic over $\Q$ coefficients. With $\F_\ell$ or $\Z_{(\ell)}$ coefficients their isomorphism relation is exactly $\sim_\ell$. More generally the motives with $\Z[S^{-1}]$ coefficients are isomorphic exactly when $S$ contains every prime for which $i\not\sim_\ell j$. All the complex varieties are isomorphic as algebraic varieties. Their common homotopy type is a wedge of $n$ spheres of dimension $k$.
\end{enumerate}
The total schemes and all geometric fibres are factorial, their ordinary Chow groups in
positive codimension vanish, and their fibres are rational. For every $M$ the map
$Y_i(\Z)\longrightarrow Y_i(\Z/M)$ is onto.
\end{theorem}

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lccc@{}}\toprule Coefficient prime & $Y_1,Y_2$ & $Y_1,Y_3$ & $Y_2,Y_3$\\\midrule
$2$ & $\cong$ & $\ncong$ & $\ncong$\\
$3$ & $\ncong$ & $\ncong$ & $\cong$\\
$\ell>3$ & $\cong$ & $\cong$ & $\cong$\\\bottomrule\end{tabular}}
\caption{Three models realize the partitions $12\mid3$ at two and $1\mid23$ at three. The comparisons are for the geometric cohomology as Galois modules in the degree of the theorem. The scheme models over each finite integral completion agree throughout the table.}\label{fig:parts}
\end{figure}

\begin{center}\small\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Question & Answer for the constructed cubics\\\midrule
What can distinguish locally isomorphic models? & Any prescribed collection of coefficient-prime partitions, already in one cohomological degree.\\
Can every prime miss an integral obstruction? & Any refinement of the common partition occurs, with an exact rule for denominators (Theorem~\ref{genus:global}).\\
Where does a smooth model have a good boundary? & Precisely where the finite order in its multiplication table is \'etale (Proposition~\ref{prop:boundary}).\\
What does the global zeta function retain? & The entire Dedekind zeta function including the ramified factors, with all its nontrivial zeros appearing as poles (Corollary~\ref{cor:zeta}).\\\bottomrule\end{tabularx}\end{center}

Here the $G_\Q$-action matters. At every individual place the local models, and hence all
their local realizations, already agree. The condition on the partitions is necessary for
comparisons of permutation lattices with isomorphic rationalizations: clearing
denominators in a rational isomorphism gives an integral map invertible at all but
finitely many primes. This applies simultaneously to all pairs in a finite list.

\section{The cubic attached to a multiplication table}

Let $A$ be a commutative unital algebra, finite free of rank $n\ge3$ over $R$, with $A/R1$
free. Take the affine space of linear functionals $x:A\to R$ satisfying $x(1)=1$,
understood over variable $R$-algebras. Its dimension is $N=n-1$. The symmetric bilinear
form
\[
                  q_x(u,v)=x(u)x(v)-x(uv)
\]
vanishes when either entry is $1$, so it pairs with $w\in\Sym^2(A/R1)$. Set $m=N(N+1)/2$,
$r=m-1$, $D=N+r$. Define
\[
                       Y_A=\{(x,w):q_x(w)=1\}.
\]
This definition commutes with base change and isomorphisms of unital algebras. In an
integral basis $1,e_1,\ldots,e_N$, with $e_ie_j=c^0_{ij}+\sum c^a_{ij}e_a$, the defining
equation in $N+m$ variables reads
\[
          \sum_{i\le j} w_{ij}
          \left(x_i x_j-c^0_{ij}-\sum_{a=1}^N c^a_{ij}x_a\right)=1.
\]
It works in residue characteristic two with precisely the indicated coefficients. Over
$\Z$ and over a discrete valuation ring considered below such a basis exists for orders in
\'etale algebras: the unit is primitive, and the quotient by its span is torsion free.

The simultaneous zeros of $q$ represent unital algebra homomorphisms from $A$, hence are
$Z=\Spec A$ as a closed subscheme of $\A^N_R$. Projection exhibits $Y_A$ as an
affine-space bundle of rank $r$ over $U=\A^N_R-Z$. Indeed, on each open where one entry of
$q$ is invertible its multiplier can be eliminated. This proves smoothness, the asserted
rationality and a cover by opens in affine space. For $R=\Z$ or a field the omitted scheme
has codimension at least two.

Localization from affine space gives zero ordinary Chow groups in all positive
codimensions on $U$, and affine-bundle invariance gives the same on $Y_A$. These schemes
are regular, so the codimension-one statement gives factoriality. Over $\mathbb C$, for an
\'etale algebra of rank $n$, the base of the bundle is the complement of $n$ points in
$\mathbb C^N$. Its homotopy type is the asserted wedge, for example by enclosing the
points in disjoint balls and using the standard punctured-space decomposition.

Degree three is minimal for this homotopy type: a smooth complex affine hypersurface of
degree at most two is, by affine linear reduction of its quadratic form, affine space, or
a split affine quadric times affine space, with at most one positive-dimensional sphere in
its homotopy type.

For $A=\OO_L$ the integral congruence assertion has an elementary proof. Fix a solution
modulo $M$ and put in $T$ the primes dividing $M$ and all primes at most $n$. At each
newly added prime choose any point: $\Spec A$ removes at most $n$ rational tuples and
$p^N>n$. Fix the coordinates modulo the resulting modulus $M'$ (only exponent one is
needed at new primes). Choose the first coordinate in the required class so that its value
is not a root of the monic characteristic polynomial of multiplication by $e_1$ on $A$.

Only the finitely many primes dividing this nonzero value can then place the base tuple on
$Z$. At each of these primes outside $T$ the remaining $N-1$ coordinates have more than
$n$ choices, so select a tuple off $Z$ by the Chinese remainder theorem. The row $q$ at
this integral base point is primitive. At arbitrary lifts of the marked multipliers the
residual is divisible by $M'$. B\'ezout applied to $q$ corrects the multipliers by
multiples of $M'$ and gives an integral solution.

\section{Cohomology and good compactifications}

Let $B$ be a finite \'etale algebra over a field $K$ of characteristic zero, and let
$S_B=\operatorname{Hom}_{K\text{-alg}}(B,\overline K)$ be its set of geometric points. For
the arithmetic applications $K=\Q$ or a local field. Purity for the finite smooth centre
of codimension $N$ gives
\[
 H^{2N-1}_{\mathrm{\acute et}}(Y_{B,\overline K},\Lambda)(N)
       \simeq \Lambda[S_B],\qquad
 M(Y_B)\simeq\mathbf1\oplus M(\Spec B)(N)[2N-1].
 \tag{1}\label{eq:pur}
\]
Here $\Lambda$ is $\F_\ell$, $\Z_\ell$ or $\Q_\ell$ for the cohomology formula; the motive
formula holds integrally. Indeed the complement localization triangle for motives is
$M(U)\to\mathbf1\to M(\Spec B)(N)[2N]$ and a rational base point of $U$ splits its first
map. The ordinary \'etale cohomology formula, with its Galois action, also follows
directly from the supported long exact sequence for the pair.

Over a finite residue field use the reduced geometric points of $Z$ for the geometric
cohomology calculation: \'etale support depends only on the closed subset, a finite
disjoint union of smooth points over the algebraic closure.

\begin{proposition}\label{prop:boundary}
Over the valuation ring $R$ of a finite extension of $\Q_p$, let $A$ be a finite free
order in a finite \'etale algebra $B$, of rank $n\ge3$. Its given smooth model $Y_A$
admits a smooth proper compactification over $R$ with relative simple normal crossings
boundary if and only if $A$ is \'etale over $R$.
For the generic variety $Y_B$, existence of such a model is equivalent to unramifiedness
of $B$, hence to trivial inertia on its unique positive geometric cohomology group for
one, or for every, $\ell$ different from the residue characteristic.
\end{proposition}
\begin{proof}
Homogenize the entries of $q$ to degree two on $\PP^N_R$. At infinity they become all $x_i
x_j$, so have no common projective zero. Their base ideal on $\PP^N_R$ is exactly the
ideal sheaf of $Z$ after the indicated twist. If $A$ is \'etale, blow up $Z$ in $\PP^N_R$
and write $P$ for the blow-up, $E$ for its exceptional divisor and $H$ for infinity. This
is smooth with disjoint relative smooth divisors $E,H$: the finite \'etale centre in the
affine chart is a relative regular embedding, locally a coordinate centre in \'etale
coordinates.

The divided homogenized row surjects $\mathcal O_P^m\to L$ for $L=\pi^*\mathcal O(2)(-E)$.
In $P\times\PP^{m-1}$ remove the inverse images of $E,H$ and the relative hyperplane
bundle of the kernel of this quotient. On $U$, $L$ is trivialized by the affine chart and
the complement of the exceptional divisor. Each surviving projective multiplier then has a
unique representative with row value one. This identifies the remaining open with the
given model. The projective hyperplane bundle is smooth over $P$, locally a coordinate
hyperplane, giving the claimed crossings, splitting components of $E$ if needed.

Conversely, cohomology with compact support for such a pair has locally constant ranks and
unramified generic monodromy for $\ell$ invertible on the base. One can resolve extension
by zero by the alternating complex of the proper smooth intersections of boundary
components and the compactification. Proper smooth base change identifies the resulting
complex with a locally constant complex; equivalently use the localization triangles on
the base and the stability of lisse complexes under cones.

Geometric duality gives equality of ordinary geometric Betti numbers on the generic and
special fibres. By~\eqref{eq:pur}, the positive Betti number in degree $2N-1$ changes from
$n$ to the number of geometric points in the special fibre of $A$. Equality is equivalent
to that finite flat rank-$n$ fibre being reduced geometrically, hence to \'etaleness. For
an arbitrary compactifiable model, unramifiedness of the untwisted permutation
representation is necessary by the same argument. A Tate twist at $\ell$ different from
the residue characteristic is unramified. Trivial inertia on $S_B$ says exactly that $B$
is unramified. Its maximal order is then finite \'etale, which gives sufficiency.
\end{proof}

In particular the canonical model for a number field is smooth at every prime. The primes
where this model admits the indicated compactification are exactly those outside the
discriminant. More precisely its Artin conductor exponent in the sole positive degree at
$p$ is $v_p(|\operatorname{disc} L|)$ by the conductor--discriminant formula for the
permutation representation \cite{Serre}. This statement also records wild ramification.

\begin{corollary}\label{cor:zeta}
For $A=\OO_L$ the Hasse--Weil zeta function over $\Z$ is
\[
                   \zeta(Y_A,s)=\frac{\zeta(s-D)}{\zeta_L(s-r)} .
\]
Every nontrivial zero $\rho$ of $\zeta_L$ gives a pole at $r+\rho$ with its full
multiplicity, and these are the only poles in $r<\Re s<r+1$.
\end{corollary}
\begin{proof}
For $q$ any finite prime power, the affine bundle gives $\#Y_A(\F_q)=q^D-q^r\#\Spec
A(\F_q)$. The Euler products give the formula, including ramified primes. For $r<\Re
s<r+1$, $-N<\Re(s-D)<1-N$, an open strip free of zeros and poles of the Riemann zeta
function since $N\ge2$ and its zeros there can only be trivial zeros at even integers.
This proves the multiplicity claim.
\end{proof}

For example let $t^3=t+1$ and $A=\Z[t]$. The discriminant is $-23$, hence this is the
maximal order. The basis $1,t,t^2$ gives a smooth affine fourfold in five variables
\[
           u(x^2-y)+v(xy-x-1)+w(y^2-x-y)=1 .
\]
Its complex points have the homotopy type of three $3$-spheres joined at a point. Its
positive cohomology twisted by $2$ is the degree-three permutation representation of the
splitting field. The prime $23$ is its unique prime of bad reduction for a smooth proper
pair, and its zeta function is $\zeta(s-4)/\zeta_{\Q(t)}(s-2)$. The conductor exponent at
$23$ is one, and the poles in the open strip $2<\Re s<3$ occur at the shifted nontrivial
zeros of this field’s Dedekind zeta function.

\section{Solvable groups and the prescribed partitions}
\begin{proof}[Proof of Theorem~\ref{th:main}]

Fix a coefficient prime $p$, a power $q=p^a$, and the group
$G_p=\mathrm{UT}_3(\F_q)$ with coordinates $(x,y,z)$ and multiplication
$(x+x',y+y',z+z'+xy')$. For an $\F_p$-linear map $f:\F_q\to\F_q$ use
\[
                         H_f=\{(x,0,f(x)):x\in\F_q\}.
\]
These twisted horizontal subgroups occur in the Sunada constructions of Brooks, Gornet and
Gustafson and of McReynolds \cite{McR}. Conjugacy by $(u,v,w)$ changes $f(x)$ to
$f(x)-vx$. Thus the conjugacy classes are indexed by additive maps modulo scalar
multiplications, giving $p^{a(a-1)}$ choices. Any two are almost conjugate: all values of
the last coordinate over a given $x\ne0,y=0$ are conjugate and the identity is shared.

The transitive sets $S_f=G_p/H_f$ have equal ordinary permutation characters and
cardinality $q^2$. On restriction to any cyclic subgroup they are isomorphic as sets,
since fixed counts of powers determine the cycle lengths.

An explicit change of basis over $\Z[1/p]$ is useful here. Identify
$S_f$ with pairs $(b,z)$ in $\F_q^2$ using the unique coset representative $(0,b,z)$.
An element $(u,v,w)$ sends this pair to $(b+v,z+w+ub-f(u))$.
For an additive character on the second coordinate indexed by $k\in\F_q^\times$ via
$z\mapsto\exp(2\pi i\operatorname{Tr}(kz)/p)$, set
\[
             d(k)= (f'-f)^*(k)/k,
             \qquad d(0)=0,
\]
where the adjoint is for the nondegenerate trace pairing
$\operatorname{Tr}_{\F_q/\F_p}(xy)$. On this character summand, translate the first coordinate by $d(k)$. This intertwines the two actions because the trace of
$k(ud(k)-f'(u)+f(u))$ is zero for every $u$. It also works on the trivial central character, where every second-coordinate shift is invisible. Each $d(k)$ is constant on the orbits of $\F_p^\times$ on $k$, so the operator descends to $\Z[1/p]$. More explicitly, add the character projectors on each such orbit; the coefficients are integer sums of roots of unity divided by $q$. The corresponding translations preserve the central projectors, and reversing them gives the inverse. The projectors are orthogonal self-adjoint idempotents in the ordinary permutation inner product. Thus multiplying this change of basis by $q$ gives an integral intertwiner $C$ with
$C^{\mathsf t}C=q^2 I$. For several differing factors the bound is the product of their $q$'s, and identical factors use the identity.
For example, take $q=4$, $f=0$ and $f'(x)=x^2$. The trace
adjoint of squaring is squaring, so $d(k)=k$. In the coset bases
the integral matrix is
\[
 C_{(c,w),(b,z)}=(-1)^{\operatorname{Tr}((c-b)(w-z))}.
\]
Row and column signs remove the terms $cw$ and $bz$. The remaining
pairing is nondegenerate on $\F_2^4$, so independent choices of
dual bases give the fourth tensor power of
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
Its Smith factors are $2^j$ with multiplicities $\binom4j$ for
$0\le j\le4$, since the two by two matrix has Smith factors $1,2$.

At $\ell=p$, use the Brauer quotient of an $\F_p H$-module,
\[
 V(H)= V^H\Big/\sum_{J<H}\operatorname{Tr}_J^H V^J .
\]
For $H$ a $p$-group and $V=\F_p[S]$ its dimension is $|S^H|$: the invariant orbit sums on
nonsingleton orbits are transfers from their stabilizers, and proper transfers have zero
coefficients on the singleton orbits. With $H=H_f$ this dimension is positive on $S_f$ and
zero on $S_{f'}$ for a nonconjugate $H_{f'}$ of the same order. In particular the two
mod-$p$ modules are nonisomorphic.

For each nontrivial partition choose $a$ large enough for one
nonconjugate subgroup per block. For index $i$ take
\[
 G=\prod_p G_p,\qquad H_i=\prod_p H_{i,p},\qquad
 S_i=G/H_i=\prod_p G_p/H_{i,p}.
\]
The permutation module is the external tensor product.
Let $U$ consist of the primes separating $i$ and $j$. Tensor the
explicit intertwiners on the factors in $U$ and identities elsewhere.
This gives an isomorphism over $\Z[1/\prod_{p\in U}p]$.
Conversely, if some $p\in U$ is a nonunit in a coefficient ring, pass
to a residue field at a maximal ideal containing $p$. The subgroup
$H_{i,p}$ acting in that factor has positive fixed-point count on
$S_i$ and zero on $S_j$. The Brauer quotients distinguish the modules.
For trivial partitions use one common field of degree at least three.

The locally cyclic realization theorem for finite solvable groups gives a Galois extension
$M/\Q$ with group $G$ all of whose decomposition groups are cyclic \cite{KK,NSW}. Put
$L_i=M^{H_i}$. For each place the restricted $G$-sets are isomorphic, because their
permutation characters are equal and the decomposition group is cyclic. The corresponding
finite \'etale local algebras are therefore isomorphic. Taking maximal orders gives the
isomorphisms over $\Z_p$.

Matrices for these local isomorphisms in the global integral bases assemble into an
invertible matrix over $\widehat\Z$ preserving multiplication and the unit, since the
ranks are finite. Apply the functor $A\mapsto Y_A$. Isomorphic local models at every
finite prime give coincident point functors on finite rings, with any unital
homomorphisms, by decomposing into local factors and using fixed $\Z_p$ isomorphisms. The
pro-representing coordinate completions are consequently isomorphic.
Equation~\eqref{eq:pur} now gives all the cohomological comparisons.

Finally, for two finite \'etale $K$-schemes, correspondences between their degree-zero
motives are matrices with coefficients constant on the Galois orbits of ordered pairs of
geometric points. Composition is matrix multiplication. Indeed each component of the
product gives precisely its orbit-sum correspondence after base change. Thus every
equivariant permutation-module isomorphism over a given coefficient ring gives an
isomorphism of their Artin motives.

Apply~\eqref{eq:pur}. Conversely the nonisomorphic mod-$\ell$ \'etale modules obstruct
isomorphism of the $\F_\ell$ motives and, by reduction, of the $\Z_{(\ell)}$ motives, as
well as of motives over a localization in which a separating prime remains a nonunit.
\end{proof}

The construction separates the coefficient primes where two motives differ from the places
at which two schemes differ locally: the local schemes agree at every place. Webster
proved the two-index, field-coefficient permutation-set assertion for every finite set of
exceptional primes, already using nilpotent groups and Cartesian products \cite[Theorem
5.3]{Web}. Cartesian products of such pairs also give finite lists of partitions by
encoding the blocks in binary.

The additional assertions here concern integral intertwiners over the specified
localization with a scalar transpose composite, their use on everywhere locally isomorphic
number fields, and the resulting cubic geometry. Earlier work of Prasad and Sutherland
studies integral and local integral equivalence of number fields \cite{Pra,Suth}. In
particular the Heisenberg subgroups, the Artin correspondence calculation and the solvable
realization theorem are prior inputs. Here they prescribe arbitrary coefficient-prime
partitions on transitive number-field examples and on globally smooth cubic forms with the
explicit good-compactification criterion.

\begin{corollary}\label{cor:weil}
Take a pair $i,j$ in Theorem~\ref{th:main}, with set $U$ of separating primes. For every
abelian variety $B/\Q$ there are reciprocal isogenies between
$\operatorname{Res}_{L_i/\Q}B_{L_i}$ and
$\operatorname{Res}_{L_j/\Q}B_{L_j}$ whose two composites equal multiplication by $Q^2$, where $Q=\prod_{p\in U}p^{a_p}$ depends only on the constructed fields.
After inverting $U$ these maps identify the two Mordell--Weil groups. At every $\ell\notin
U$ they identify the $\ell$-primary Selmer groups and the $\ell$-primary Tate--Shafarevich
groups. The ordinary ideal class groups of the fields also become isomorphic after
inverting $U$.
\end{corollary}
\begin{proof}
Over the common Galois splitting field the Weil restrictions are products of copies of $B$
indexed by $S_i,S_j$. The integer matrices $C,C^{\mathsf t}$ constructed above act by
addition and integer multiplication, descend by equivariance, and have both composites
$Q^2I$. Thus they are isogenies. If $g=\dim B$, each has degree $|\det C|^{2g}=Q^{2gn}$,
by Smith normal form over the splitting field. Their maps on rational points have kernel
and cokernel killed by $Q^2$.

On $\ell$-primary Kummer local conditions, Selmer groups and locally trivial torsors the
maps are inverse up to the automorphism $[Q^2]$. The identifications of these groups for a
Weil restriction with those for $B$ over its field follow from Shapiro's lemma globally
and at the places in each completion. For ideal class groups apply the same integral
matrices to the Weil restrictions of $\mathbb G_m$. The resulting maps on finite ideles
preserve maximal compact subgroups at each place by compactness, and carry principal
ideles to principal ideles. They descend to ideal class groups with the same composites,
now in multiplicative notation. No finiteness of Tate--Shafarevich groups is required.
\end{proof}
A prime that separates $i,j$ also separates all affine-space stabilizations of their
generic cubics, by homotopy invariance of ordinary \'etale cohomology.

\subsection{A global partition invisible at every coefficient prime}

In Theorem~\ref{th:main} integral isomorphism is the intersection
of the local tests on coefficients. One can prescribe a strictly
finer integral partition, and determine exactly which denominators
remove the extra obstruction.

\begin{theorem}[Integral refinement and the primes to invert]\label{genus:global}
In addition to the equivalence relations $\sim_\ell$ of
Theorem~\ref{th:main}, prescribe any equivalence relation $\approx$
refining their intersection. One can retain the local scheme
isomorphisms, the complex isomorphisms, the geometric properties
and all the coefficient-prime partitions of that theorem, with
\[
 M(Y_{i,\Q};\Z)\simeq M(Y_{j,\Q};\Z)
                        \quad\Longleftrightarrow\quad i\approx j .
\]
More precisely, put $U_{ij}=\{\ell:i\not\sim_\ell j\}$. Over
$\Z[S^{-1}]$ the motives agree exactly when $U_{ij}\subseteq S$
and at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $i\approx j$,
\item $2\in S$ or $3\in S$,
\item the primes in $S$ prime to $6$ generate
$(\Z/24)^\times/\{\pm1\}$.
\end{enumerate}
In particular one genus at all coefficient primes can contain
at least $2^d$ distinct integral motives from degree-$96^d$
fields for every $d\ge1$. For these examples no single prime
greater than three suffices, but inverting $5$ and $7$ together does.
\end{theorem}
\begin{proof}
By \eqref{eq:pur} it suffices, and is necessary, to compare the
permutation lattices over the coefficient ring. Indeed maps from
the twisted Artin summand to the unit vanish by negative weight.
Thus an isomorphism and its inverse are triangular, giving inverse
maps on the twisted summands. Cancel their common twist
\cite{VoevCancel} and use the correspondence calculation above.

Use the group $D=16{\rm T}1654$ and its two transitive sets
$A_0,A_1$ of size $96$ in Sutherland \cite[\S4.4]{Suth}.
Their restrictions to every solvable subgroup are isomorphic
as sets. We calculate precisely when the two permutation modules
are isomorphic over $R=\Z[S^{-1}]$. Write the five double-coset
coefficients of an intertwiner as $x\in R^5$. Sutherland's
determinant formula gives, up to sign,
\[
 y_1y_2^5 y_3^{15}y_4^{30}y_5^{45},\qquad
 y=Cx,\qquad
 C=\begin{pmatrix}
 5&6&10&15&60\\
 1&-6&-10&3&12\\
 3&2&-2&-7&4\\
 3&-2&2&1&-4\\
 1&2&-2&3&-4
 \end{pmatrix}.
\]
Thus all five entries must be units. Normalize $y_1=1$. The
remaining condition is $By\in96R^5$, where
\[
 B=96 C^{-1}=
 \begin{pmatrix}
 1&1&9&18&9\\
 1&-5&5&-10&15\\
 1&-5&-3&6&-9\\
 1&1&-7&2&9\\
 1&1&1&-2&-3
 \end{pmatrix}.
\]
If $2$ is inverted, use $(1,-1,1,-1,1)$ modulo three. If $3$
is inverted, use $(1,1,15,3,25)$ modulo $32$, where $-1,3$
generate the full unit group. These rows admit unit lifts in
each case, and multiplication by $B$ gives zero in the indicated
modulus. If both primes are inverted the condition is empty.

Otherwise the possible residues of units are the subgroup of
$(\Z/96)^\times$ generated by $-1$ and $S$. If its image modulo
$24$ is full, the subgroup itself is full. Indeed the kernel of
reduction is generated by $25$ and is the square subgroup.
A subgroup surjective modulo squares in a finite abelian $2$-group
is the whole group. The choice $(1,5,7,23,53)$ now works modulo
$96$.

For necessity a proper image modulo $24$ lies in one of
$\{\pm1,\pm r\}$ with $r=5,7,11$. The following table gives the
number of possibilities after each successive row of $B$.
\[
\begin{array}{c|rrrrr}
 r&1&2&3&4&5\\\hline
 5&2048&128&64&64&0\\
 7&2048&128&128&128&0\\
 11&2048&128&0&0&0
\end{array}
\]
To reproduce it put $T=\{0\le a<96:a\bmod24\in\{\pm1,\pm r\}\}$.
For each $(b,c,d,e)\in T^4$, start with $(1,b,c,d,e)^t$ and
read the rows from the top. Increment the counter of a row if
its dot product is zero modulo $96$, stopping at the first
failure. This uses $16^4$ tuples per line of the table and
proves the asserted criterion for $A_0,A_1$.

Now encode the $\approx$-classes by distinct binary words of
length $d$. Append to the transitive set $S_i$ of Section~4 the
product of $d$ sets $A_0,A_1$ selected by the word for $i$,
using a separate copy of $D$ at each position. The product is
transitive. An isomorphism of product modules implies one on
each factor by taking invariants under all the other groups.
Their set is transitive, so the invariant line is generated by
the orbit sum over any coefficient ring. The converse follows
by tensoring. In particular the new factors agree over every
$\Z_{(\ell)}$, since at least one of $2,3$ is then a unit.

The group $D$ has a regular realization over $\Q(t)$
\cite[\S4.4]{Suth}. Hilbert irreducibility gives $d$ specializations
linearly disjoint from one another and from the solvable extension
already chosen. At each step apply irreducibility to a primitive
element of the compositum with the previous constant extension,
retaining its full degree. The compositum group is the indicated
direct product. Every local decomposition group projects to a
cyclic group on the original factor and to solvable groups on
the new factors. Hence the product sets agree locally. Taking
fixed fields of their point stabilizers and then maximal orders
gives the required cubics. When every local partition is trivial,
omit the original factor altogether and take all $2^d$ words.
The quotient of units modulo $24$ by signs is a Klein four
group with independent classes $5,7$. The pair $7,11$ also works
and avoids every prime dividing $|D|=5760$.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[How many primes must be inverted?]\label{q:genus}
For each $m\ge3$, can two locally isomorphic number fields in
a common Galois extension with group $G$ give cubics whose
generic motives agree over every $\Z_{(\ell)}$, but for which
the least size of a finite set $S$ of primes prime to $|G|$
giving agreement over $\Z[S^{-1}]$ is $m$?
Theorem~\ref{genus:global} gives $m=2$. Taking further products
of that pair repeats the same condition on units, so it never
raises the minimum.
\end{question}

\section{Real homology and integral isomorphism}

Write $\widehat{\OO}_F=\prod_{v\text{ finite}}\OO_{F_v}$ for a number field $F$, and let
$V_\R(F)$ be its set of real places.
\begin{theorem}\label{real:places}
Fix finitely many connected finite pointed CW complexes $T_1,\ldots,T_l$, a nonempty
finite set $I$, and a label function
\[
                    j:I\times V_\R(F)\longrightarrow\{1,\ldots,l\}.
\]
Let $m=4u-1$, $u\ge1$. For every sufficiently large $d$ and then every sufficiently large
$c$, there are smooth affine cubic hypersurfaces $Y_a/\OO_F$ for $a\in I$ such that
\[
 Y_a(F_v)\simeq S^c\vee S^{c+m}\vee\Sigma^{c+d}T_{j(a,v)}
                         \vee\Sigma^{c+d+m}T_{j(a,v)}
                       \qquad(v\in V_\R(F)).
\]
All are isomorphic over $\widehat{\OO}_F$. For a finite extension $L/F$, if
$j(a,v)=j(b,v)$ at every real $v$ that extends to a real place of $L$, then $Y_a$ and
$Y_b$ are isomorphic over $\OO_L$. In particular there is one complex algebraic variety
underlying all these real loci. The geometric fibres are rational and factorial; all cubic
terms are disjoint products of distinct variables. The models can be affine spaces modulo
every power of any prescribed nonzero proper ideal of $\OO_F$. Their generic fibres
satisfy strong approximation away from infinity, and $Y_a(\OO_F)\to Y_a(\OO_F/\mathfrak
a)$ is onto for every nonzero ideal $\mathfrak a$.
\end{theorem}

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lcc@{}}\toprule Model & Real place $v_1$ & Real place $v_2$\\\midrule
$Y_a$ & $T_1$ & $T_2$\\
$Y_b$ & $T_1$ & $T_3$\\\bottomrule\end{tabular}}
\caption{For a base with two real places, the entries specify the spaces in the two shifted summands. If an extension has real places only over $v_1$, the two surviving labels agree, and the theorem identifies the integral models over that extension.}\label{fig:places}
\end{figure}

\begin{corollary}\label{cor:groups}
For arbitrary finitely generated abelian groups $A_{a,v}$ there are such models with
\[
                      H_D(Y_a(F_v);\Z)=A_{a,v}
\]
in one common degree $D$. They can be chosen so that for every finite extension $L/F$ the
following are equivalent:
\begin{enumerate}
\item $Y_a\otimes\OO_L\cong Y_b\otimes\OO_L$;
\item $Y_a\otimes L\cong Y_b\otimes L$;
\item $A_{a,v}\cong A_{b,v}$ at every real $v$ admitting a real extension to $L$.
\end{enumerate}
\end{corollary}
\begin{proof}
Use one label per isomorphism type and take a Moore space with that reduced homology in
degree $e\ge2$, using spheres for free summands. In the theorem take $D=c+d+m+e$. If a
real embedding extends and its groups differ, even the real loci cannot be homeomorphic.
The other implications follow from the theorem.
\end{proof}
Over $F=\Q$ distinct groups give cubics isomorphic over every $\Z_p$ and whose number-ring
extensions agree exactly for the totally imaginary number fields. Over a field with $r$
real places, selecting two different groups independently at each place gives $2^r$ such
integral models. After base change the number of distinct types is $2^{r'}$, where $r'$
counts the original real places still admitting a real extension.

Infinite collections of distinct real forms of smooth rational affine varieties are known
\cite{DFM,Bot}. The assertion here prescribes finite lists of real homotopy types and
controls integral isomorphism at every finite place and under extension.

\begin{corollary}\label{cor:weights}
Suppose a weighted sum $\sum_n a_n\widetilde b_n(Y(\R);\Q)$ with
weights in an abelian group is determined on these cubics over $\Z$
by the complex variety and the $\widehat\Z$-model.
Then $a_{n+1}=-a_n$ for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Compare the point and a fixed positive-dimensional sphere as inputs.
Varying $c$ for $m=3,7$ gives
$a_{n+3}=a_{n+7}=-a_n$ for all large $n$.
Applying the first relation twice gives $a_{n+7}=a_{n+1}$.
\end{proof}

\section{Integral similarities of the four-square form}
Put $q(x)=x_0^2+x_1^2+x_2^2+x_3^2$, the norm of the Hamilton quaternion order. Over any
ring, left multiplication by $h$ has
\[
              M_h^tM_h=q(h)I_4,\qquad M_{\bar h}M_h=q(h)I_4.
\]
Thus a unit norm gives an invertible similarity of $q$, and applying the same matrix on
$u$ blocks gives a similarity of the sum $q_u$ of $4u$ squares.

\begin{lemma}\label{lem:norm}
Let $D$ be a positive rational integer divisible by $10$. For a number field $L$ and
$r\in\OO_L[1/D]^\times$, if $r$ is positive at every real place of $L$, some quaternion
$h\in(\OO_L[1/D])^4$ has $q(h)=r$.
\end{lemma}
\begin{proof}
The Hasse--Schilling norm theorem gives a quaternion over $L$ of norm $r$: the Hamilton
algebra is ramified at the real places and has no other global sign condition
\cite[Thm.~14.7.4]{Voight}. At each finite place away from $D$, the residue characteristic
is odd and $r$ is a unit. Every nonzero residue is a sum of two squares, by the
finite-field norm from the quadratic extension, or by the split norm when $-1$ is square.
At least one of the two variables is nonzero; Hensel lifting gives an integral quaternion
of norm $r$ there.

The norm-$r$ variety, using its rational point, is a translate of the norm-one group. This
simply connected group satisfies strong approximation off the archimedean places and
places of $D$: a place above $5$ is split since $-1$ is square in $\Q_5$
\cite[Thm.~28.5.3]{Voight}. The product of the integral norm-$r$ sets outside $D$ is
nonempty and open in the restricted product (the chosen order is maximal at almost all
places). Approximating in that open gives the stated integral quaternion. The same norm
theorem locally gives $q(h)=r$ over any nonarchimedean completion, without a sign
restriction.
\end{proof}

For a concrete illustration, $-1$ is a four-square unit norm in every $\Z_p$. At odd
primes use the preceding finite-field argument. At $2$ take $(\sqrt{-7},1,1,2)$, since
$-7\equiv1\pmod8$. Thus the equations $q_u=1$ and $q_u=-1$ are integrally isomorphic at
every finite prime, whereas their real loci are $S^{4u-1}$ and the empty set.

\section{A smooth centre with prescribed real suspension}
\begin{lemma}\label{lem:real-centre}
For a connected finite pointed CW complex $T$ and every sufficiently
large $d$, a smooth affine cubic $X/\Z$ satisfies
$X(\R)\simeq\Sigma^d T$.
\end{lemma}
\begin{proof}
Choose a compact smooth regular neighbourhood $M$ of a finite
polyhedral model of $T$ in $\R^n$. Place $M$ in a chart of $S^n$
and push its interior into the ball by a small positive
boundary-defining function. This gives a proper smooth embedding
in $D^{n+1}$ transverse to the boundary. By Calcut--King
\cite[Lemmas 2 and 3]{CK}, $\operatorname{int}M$ is a regular
polynomial zero set in $\R^{n+1}$.

We detail why the polynomial $f$ can have integer coefficients.
In the construction of the end in \cite[Lemma 2]{CK}, the compact
hypersurfaces have transverse intersections and positive definite
leading forms. Multiply their equations by powers of $1+\|z\|^2$
so the degrees exceed the number of marked crossings. Move the
crossings slightly to distinct rational points and approximate the
coefficients by rationals. Subtract the new values at the crossings
times rational Lagrange polynomials. Products of separating affine
linear factors give interpolants of lower degree with bounded
coefficients as the crossings move. Thus the corrections tend to
zero, the leading forms stay definite and compact isotopy preserves
the arrangement. The remaining small constants in the end construction
satisfy strict inequalities and can be rational. In the weighted
approximation of \cite[Lemma 3]{CK}, the difference $v$ from this
rational end polynomial is compactly supported. Approximate
$(1+\|z\|^2)^{k+1}v$ on the stereographic sphere in $C^1$ by a
rational polynomial. Pull back and divide by the same weight.
The bounded derivative of inverse stereographic projection gives
the required error $\epsilon(1+\|z\|^2)^{-k}$ in value and first
derivatives. Clearing positive denominators preserves regularity.

For a smooth real function $g$ with regular zero set $F$ based at
$x_0$, the zero set $H$ of $g(x)+uv$ has type $\Sigma(F,x_0)$.
Indeed the section $u\mapsto(x_0,u,0)$ is an equivalence over
$u\ne0$. Compute the total homotopy cofiber of the section square
for $\R^*\subset\R$ and $H_{u\ne0}\subset H$, adjoining disjoint
basepoints. Taking section cofibers first gives $(H,(x_0,0,0))$.
Tubular excision in the other order gives the cofiber of
$S^1\to S^1\wedge(F\times\R)_+$ induced by the basepoint, since
$du$ trivializes the normal line. This is the asserted suspension.

To secure smoothness in every characteristic put
\[
 h=f^2+\sum_i(\partial_i f)^2,\qquad G=f+(ha-1)b .
\]
Over $\R$ we have $h>0$, so $a'=ha-1$ gives one suspension.
On $h=0$ the derivative in $b$ is $-1$. On $h\ne0$ a singular
zero in the new coordinates would force $f=df=0$, a contradiction.
Finally compute $G$ by a multiplication circuit. For each product
$LM$ introduce the three errors $u-L,v-M,uv-w$ with new variables.
Let $P$ be the affine output and $e$ the error vector. The variables
can be replaced triangularly by $e$, and $P-G=\sum e_iD_i$.
Translating the multipliers in $P+\sum e_i z_i$ by $D_i$ gives
$G+\sum e_i z_i$. This cubic is smooth, and each additional split
pair raises the real suspension by one. A redundant product ensures
degree three.
\end{proof}

\section{Placing the centres}\label{real:placeproof}
\begin{proof}[Proof of Theorem~\ref{real:places}]
By Lemma~\ref{lem:real-centre}, for every sufficiently large common $d$
choose $X_j/\Z$ with $X_j(\R)\simeq\Sigma^d T_j$.
Increase ambient dimensions by affine factors to make all $X_j\subset\A^n$ hypersurfaces
of the same dimension. For each $a,j$, weak approximation gives a nonzero
$\delta_{a,j}\in\OO_F$ positive at precisely the real places $v$ with $j(a,v)=j$ and
negative at the other real places (clear denominators by a positive integer). Choose $D$
divisible by $10$, all rational primes under the prime divisors of the $\delta_{a,j}$, and
all primes under the prescribed ideal.

Use separate affine blocks for each $j$, consisting of $x_j\in\A^n$, $y_j\in\A^{4u}$ and
$z_j\in\A^{4u}$. In an additional selector affine space use the distinct standard basis
vectors $e_j$. At $e_j$ place the closed subscheme
\[
       x_j\in X_j,\qquad q_u(y_j)=\delta_{a,j},\qquad z_j=0
\]
with all unused blocks set equal to zero. Denote the disjoint union by $Z_a\subset P$ in
the common affine ambient space $P$. Each union has a finite row of polynomial generators,
for instance the product ideal of its comaximal chamber ideals. Add a coordinate $s$ and
the extra equation $Ds-1=0$. The resulting centre is supported over $\OO_F[1/D]$.

Replace each gate $LM$ by a triple of errors
\[
 u'-L,\qquad v'-M,\qquad u'v'-t,
\]
using $t$ as output. Append the affine outputs for the generators
of $Z_a$ and the equation $Ds-1$. Pad with zero coordinates and
zero rows to obtain a common number $h\ge2$ of error coordinates
and $e$ equations. Denote the row by $f_a$ and set
$Y_a^0=\{w\cdot f_a=1\}$. The only cubic terms are disjoint
products of two gate operands with their multiplier.

The change to error coordinates has a triangular inverse. Subtracting
multiples of the errors from the outputs, with the dual change of
multipliers, identifies $Y_a^0$ with an affine bundle over
\[
 (P\times\A^{1+h})\setminus
 (Z_a\times\{Ds=1\}\times\{0\}).
\]
Indeed, on each chart solve for the multiplier of a unit entry.
This proves smoothness and fibrewise rationality. Excision in
codimension at least two and affine-bundle invariance give trivial
divisor class group on every field fibre and $\mathrm{Cl}(\OO_F)$
on the total space. Modulo each power of the prescribed ideal,
$Ds-1$ is a polynomial unit. Eliminating its multiplier gives
compatible affine-space isomorphisms.

\smallskip\noindent\emph{Integral isomorphisms.}
Take $R=\OO_L$ for the extension in the theorem or $R=\widehat{\OO}_F$. Set $S=R[1/D]$.
For every $j$, $r=\delta_{b,j}/\delta_{a,j}$ is a unit of $S$. In the number-field case it
is positive at all real places of $L$ and Lemma~\ref{lem:norm} gives a quaternion of that
norm in $S$. For the finite integral adeles, choose integral quaternions locally at the
places away from $D$ by Hensel lifting. At the finitely many places of $D$ choose
arbitrary local quaternions of norm $r$, then clear all their denominators by one power of
$D$. Together these coordinates belong to $S$. The resulting $M\in\mathrm{GL}_{4u}(S)$
sends the equation of the $a$th quadric to the $b$th at position $j$.

The extra zero block $z_j$ allows this isomorphism of centre ideals over $S$ to extend to
a polynomial automorphism over $R$. In the variables $(y_j,z_j)$ use
$\operatorname{diag}(M,M^{-1})$. This is a product of elementary matrices over $S$: in
block notation
\[
 \begin{pmatrix}I&M\\0&I\end{pmatrix}
 \begin{pmatrix}I&0\\-M^{-1}&I\end{pmatrix}
 \begin{pmatrix}I&M\\0&I\end{pmatrix}
   =\begin{pmatrix}0&M\\-M^{-1}&0\end{pmatrix},
\]
and multiplying by the analogous signed interchange matrix gives the diagonal. Lift the
entries of each elementary factor along $R[s]\twoheadrightarrow S$, $s\mapsto1/D$. The
lifted product is a polynomial automorphism over $R[s]$. On the centre $Ds=1$ its
restriction gives the desired independent linear change in every block. Because both
ideals contain $Ds-1$ and are inverse images from $S$, this identifies the centre ideals
over $R$. The identical gate errors introduce only zero coordinates.

Finally for two length-$e$ rows $f,g$ generating the same ideal, $(f,0)$ and $(0,g)$ are
elementarily equivalent in length $2e$. Add combinations of the first block to obtain
$(f,g)$ and subtract combinations of the second to eliminate $f$. Thus taking
$Y_a=Y_a^0\times\A^e$ once and for all makes the affine cubics isomorphic over $R$. This
construction gives one scheme isomorphism over the full product ring $\widehat{\OO}_F$,
without requiring any commutation of polynomial algebras with infinite products.

\smallskip\noindent\emph{Real homotopy type.}
Let $U_0$ be the real complement before the $h$ error coordinates
are adjoined. At $v$ only the component
$Z=X_{j(a,v)}(\R)\times S^m$ is nonempty. Its conormal bundle is
freely generated by the selector and unused coordinates, the equation
on $s$, and the hypersurface and sphere equations. Write $c_0$ for
its rank. Excision gives $\Sigma U_0\simeq\Sigma^{c_0}Z_+$.
The stabilized complement is covered by $U_0\times\R^h$ and
the ambient space times $\R^h-0$. Their homotopy pushout is
$U_0*S^{h-1}\simeq\Sigma^h U_0$. The affine bundle has contractible
fibres. Thus for $c=c_0+h-1$ the product splitting gives
\[
 \Sigma^c(X_j(\R)\times S^m)_+
 \simeq S^c\vee S^{c+m}\vee\Sigma^c X_j(\R)\vee\Sigma^{c+m}X_j(\R).
\]
Increasing the number of zero-coordinate errors one at a time gives every sufficiently large $c$.

\smallskip\noindent\emph{Approximation.}
In straightened coordinates there are at least two split pairs $u_iv_i$ with both entries
independent of the remaining polynomial $A(x)$, giving $A(x)+\sum u_iv_i=0$. The free
factors have strong approximation. Given finite-adelic neighbourhoods, take a finite set
$T$ of constrained places and require integrality elsewhere. At the places of $T$ perturb
within the neighbourhoods until the vector $u$ is nonzero; the divisor $u_1=0$ has empty
interior in the smooth integral generic fibre.

Choose a nonzero $d_0\in\OO_F$ supported at places of allowed denominators and
sufficiently divisible to clear these denominators; powers of each prime ideal are
principal since the class group is finite. For $s_0\ge\max(2,\deg A)$ put $x'=d_0x$,
$u'=d_0u$, $v'=d_0^{s_0-1}v$. The multiplied equation has integral polynomial
$d_0^{s_0}A(x'/d_0)$ and split pairs $u'_iv'_i$.

Choose an integral ideal $J$ supported at $T$ giving the requested precision after
scaling, and put $I=\prod_{v\in T}\mathfrak p_v^{\min_i v(u'_{i,v})}$. Choose simultaneous
integral approximations by CRT modulo $JI$ and to higher prime-power precision at each
place of $T$ than the indicated minimum valuation. One may arrange $(u'_i)_i=I$: choose
$u'_1\ne0$ and force $u'_2$ nonzero modulo every prime outside $T$ dividing $u'_1$.

The residual of the multiplied equation belongs to $JI$ by the chosen congruences. Since
$JI=\sum_i u'_iJ$ it can be eliminated by changes of the $v'_i$ in $J$. Rescale to get the
desired rational point. Taking $d_0=1$ shows density of integral points in the product of
integral local points. Every point modulo $\mathfrak a$ lifts there by smoothness, and the
open split-pair chart gives local points at all other primes.
\end{proof}

\section{Integral images independent of the coefficient-prime partitions}

\begin{proposition}\label{prop:product}
Let $K$ be a number field, $V$ a smooth geometrically integral
quasi-projective $K$-variety, and $Q$ a Zariski locally trivial
affine-space bundle over $\A^d_K-Z$, where every component of the
closed set $Z$ has codimension at least two. Then
\[
 (V\times Q)(\mathbb A_K)^{\mathrm{desc}}
       = V(\mathbb A_K)^{\mathrm{desc}}\times Q(\mathbb A_K).
\]
The same product formula holds for the Brauer--Manin and
\'etale Brauer--Manin sets. All are equalities of subsets before
intersecting with any integral local conditions.
\end{proposition}
\begin{proof}
Pullback along $V\times Q\to V$ gives an equivalence of finite
\'etale covers and an isomorphism on cohomological Brauer groups.
Indeed, adjoining affine coordinates has both properties over a
smooth characteristic-zero base. Removing $V\times Z$ preserves
them by purity of the branch locus and purity for the Brauer group
of a regular scheme. Passing to the affine-space bundle preserves
them again: use Zariski descent for finite \'etale covers, and affine
homotopy invariance locally for the complexes of $n$th roots of
unity, with Picard invariance and the Kummer sequence for the Brauer
group. These assertions also hold on every smooth finite \'etale
cover of $V$, componentwise. In particular every torsor under a
finite \'etale $K$-group on the product is the pullback of a torsor
on $V$, with its action, and twisting commutes with pullback.
For each twist $V'$ the Brauer classes on $V'\times Q$ are exactly
the pullbacks from $V'$. A Brauer-orthogonal adelic lift on $V'$
can thus be paired with any adele of $Q$; conversely projection
preserves orthogonality. Taking the union over twists and the
intersection over torsors proves the \'etale Brauer--Manin formula.
The equality with full descent for smooth geometrically integral
quasi-projective varieties over a number field is Theorem~1.5 of
Cao--Demarche--Xu
(\href{https://arxiv.org/abs/1604.02709}{Comparing descent obstruction and Brauer--Manin obstruction}).
\end{proof}

\subsection{A common generic fibre with arbitrary integral image}
We give the arithmetic construction needed for the product, including
the descent calculation at the inverted places.

\begin{lemma}\label{lem:integral}
Let $D=\OO_{K,S}$, with $S$ any finite set of finite places, and
let $E_e\subseteq D^s$ be a uniformly computably enumerable family.
There are principal opens $U_e$ of affine space over $D$ marked by
projection to $t\in\A^s$, with a common marked generic fibre $V$ and
$t(U_e(D))=E_e$. Their finite-ring point functors agree naturally.
The same local identifications preserve their entire integral descent
sets, with arbitrary field points allowed as the ambient condition at
$S$. At a real place the open contains the whole real affine space.
\end{lemma}
\begin{proof}
Choose distinct rational primes $l,q$ outside the set $B$ of rational
primes below $S$. There is a polynomial $P(z,t,x)$ over $D$ whose
zero set projects on $D$-points to $\{(l^e,t):t\in E_e\}$. Indeed
$\OO_K$ is Diophantine in $D$ by \cite[Prop.~2.1]{Sh}, and $\Z$
in $\OO_K$ by \cite[Cor.~1.2]{ABHS}. Apply the
Davis--Putnam--Robinson--Matiyasevich theorem to integral-basis
coordinates of numerators and nonzero denominators, then cross
multiply. A norm form on linearly independent elements of a finite
extension combines the resulting equations into one.

Put $d=[K:\Q]$, take an even $m>d$, set $b_0=l\prod_{p\in B}p$
and $c_j=b_0(1+jb_0)$ for $1\le j\le d+1$. Use coordinates
$(t,x,y,b,v,w)$ and put
\[
\begin{aligned}
 A(T)&=\prod_{j=1}^{d+1}(1+c_j T^m),& z_e&=l^e(1+ly),\\
 F_e&=bA(P(z_e,t,x))-1,& h_e&=F_e(lv-1)(qw-1),\\
 U_e&=D(A(h_e)).
\end{aligned}
\]
Here $D(g)$ denotes the principal open of $g$. Where $l$ is invertible
use $z_e$ as coordinate. On local rings where it is a nonunit keep
all coordinates except $b$ and replace $b$ by
$bA(P(z_e,t,x))/A(P(z_{e'},t,x))$. Both factors are units, and the
two comparisons preserve $F,h$. Local maps preserve the choice of
formula. A homomorphism to a finite local ring from a finite product
of local Artin rings factors through one factor and is local there.
This proves naturality on finite rings.

\smallskip\noindent\emph{Detecting noninvertible primes.}
Suppose $u_{j,\nu}=1+c_j T_\nu^m$ are nonzero at all places, units
outside $S$ at finite places, and the ideles $(u_{j,\nu})_\nu$
pair trivially with all characters pulled back from $\Q$.
Their norms to $\Q$ are positive at infinity. Divide each norm
idele by the positive rational $s_j$ with its finite valuations.
The finite components are then units, hence all one by rational
cyclotomic reciprocity. For $p\in B$ and $\nu\mid p$, normalized
additive valuations give
\[
 \operatorname{ord}_\nu u_{j,\nu}
 =\min\{0,\operatorname{ord}_\nu p+m\operatorname{ord}_\nu T_\nu\},
\]
with the usual convention at zero. A tie is impossible since
$0<\operatorname{ord}_\nu p\le d<m$. Thus $s_j=s$ is independent
of $j$. At each $p$ the polynomial
\[
 \prod_{\nu\mid p}N_{K_\nu/\Q_p}(1+X T_\nu^m)
\]
takes the value $s$ at the $d+1$ distinct $c_j$ and has degree at
most $d$. It is identically one by its constant term. Degrees add
in the product, so every finite $T_\nu$ vanishes. On diagonal
points reciprocity is automatic. In particular $A(T)\in D^\times$
for $T\in D$ forces $T=0$.

Apply the test to $h_e$ on an integral point. Neither $1/l$ nor
$1/q$ is in $D$, so $F_e=0$. Applying the test again gives $P=0$.
Then $z_e=l^i$ with $t\in E_i$, and valuations above $l$ force
$i=e$. Conversely take $y=0,b=1$ and any witness $x$ for $t\in E_e$.

\smallskip\noindent\emph{Full descent.}
On $V$ the units $1+c_jh_e^m$ define cyclic Brauer classes with
each rational character. Orthogonality gives the preceding idele
test by norm compatibility. Hence $h_e=0$ at every finite place,
including $S$. Conversely each such local point is joined inside
$V$ by affine lines to the rational point with $v=1/l,w=1/q$
and other coordinates zero. If $F_e=0$ move $v$ first, then use
the two hyperplanes. Twist any finite \'etale torsor by its fibre at
that rational point. The lines lift from the chosen rational lift
because affine lines in characteristic zero have no nonconstant
geometric finite \'etale covers. Brauer evaluations on the lifts
are constant by homotopy invariance. Real points are unrestricted
by positivity, path lifting and local constancy. Complex evaluations
vanish. The lifts are adelic by finiteness after spreading out.
Reciprocity at the rational lift now gives the \'etale Brauer--Manin
condition, hence full descent by Cao--Demarche--Xu as above.
\end{proof}

\begin{corollary}\label{cor:independent}
Over $\Q$, every list of coefficient-prime partitions in
Theorem~\ref{th:main} and every uniformly computably enumerable family
$E_e\subseteq\Z^s$ occur independently in integral models of one
complex affine variety. Their index pairs are $(i,e)$. The marked
integral image is $E_e$, and for every pair of models their geometric
mod-$\ell$ cohomology modules in degree $k=2n-3$ are isomorphic
as $G_\Q$-modules exactly when $i\sim_\ell j$. Their local integral
adelic identifications carry the entire full descent sets onto one
another. The products have naturally isomorphic finite-ring point
functors. For each fixed $i$ their marked generic fibres over $\Q$
are isomorphic as $e$ varies.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:integral} with $K=\Q$ and $S=\varnothing$.
Take $Y_i\times U_e$ with its marking on $U_e$.
Each $Y_i$ has an integral point, so its factor has no effect on
the integral image. Proposition~\ref{prop:product} applies to $Y_i$.
At every finite place use a $\Z_p$-isomorphism of the cubic factors
and the comparison on $U_e(\Z_p)$; at infinity use the real
isomorphism and the real comparison. The resulting identification
preserves the full descent set even though the local maps between
different $i$ need not glue over $\Q$. Product decompositions at
prime ideals in finite rings give the finite-ring assertion.
Each model is a principal open in a cubic times an affine space;
all have the same complex algebraic isomorphism type.

Since $H^0(V_{\overline\Q},\F_\ell)=\F_\ell$ and the only positive
cohomology of the geometric cubic is in degree $k$, the natural
K\"unneth isomorphism in degree $k$ gives
\[
 H^k((Y_i\times V)_{\overline\Q},\F_\ell)\cong
 H^k(V_{\overline\Q},\F_\ell)\ \oplus H^k(Y_{i,\overline\Q},\F_\ell).
\]
The common summand cancels by Krull--Schmidt, since all modules
factor through a common finite quotient. This proves the stated
criterion also between distinct $e$. Tensoring the motivic
isomorphisms of Theorem~\ref{th:main} with the common motive
of $V$ gives isomorphisms over precisely the same localizations
$\Z[S^{-1}]$: if a separating prime remains, reduction and the
displayed \'etale realization rule out an isomorphism.
\end{proof}

\subsection{Three independent prescriptions}
For the real factor we use the quaternion construction of
Theorem~\ref{real:places} and Section~\ref{real:placeproof}.
It gives a cubic $Q_a$ with an integral point, an affine bundle
over the complement of a smooth centre in characteristic zero,
and the real homotopy type in the next statement. The common number
of extra zero coordinates can be increased arbitrarily. Over the
finite integral adeles the comparison comes from an ambient change
of coordinates on the ideals of the centres. This last property
will allow us to replace two cubic equations by one.

\begin{corollary}\label{cor:triple}
Fix a number field $K$ and coefficient-prime partitions $\sim_\ell$ of a finite set $I$ as
in Theorem~\ref{th:main}. At each real place $v$ prescribe a label $j(a,v)$ from a finite
list of connected finite pointed complexes $T_j$, for each member $a$ of another finite
index set. Fix a uniformly computably enumerable family $E_e\subseteq\OO_K^s$. There are
smooth affine models $X_{i,a,e}/\OO_K$ of one complex algebraic variety, with one marked
map to $\A^s$ on each model, with the following simultaneous properties.
\begin{enumerate}
\item In one common degree $k$, the geometric mod-$\ell$ cohomology modules of $X_{i,a,e}$ and $X_{i',a',e'}$ are isomorphic as $G_K$-modules exactly when $i\sim_\ell i'$. In every degree below $k$ these modules agree across all three indices.
\item For any fixed $m=4u-1$, $u\ge1$, and suitable common shifts $c,d$, the entire real homotopy type at $v$ is
\[
 X_{i,a,e}(K_v)\simeq S^c\vee S^{c+m}\vee\Sigma^{c+d} T_{j(a,v)}\vee\Sigma^{c+d+m}T_{j(a,v)}.
\]
In particular one may prescribe the whole group $H_D(X_{i,a,e}(K_v);\Z)=A_{a,v}$ for
arbitrary finitely generated abelian groups in one common degree $D$.
\item The marked integral image is $E_e$. All finite-ring point functors agree, and at all finite places the same local identifications match the projections of the entire integral descent sets. The full descent condition on each model pulls back from its integral-image factor, with every archimedean component unrestricted. Each model is a principal open in a product of two cubic hypersurfaces and an affine space. For fixed $i,a$ the marked generic fibre over $K$ is independent of $e$.
\end{enumerate}
These conclusions also hold with $\OO_K$ replaced by $\OO_{K,S}$ for any finite set $S$ of
finite places, with unrestricted field points as the local ambient condition at $S$.
\end{corollary}
\begin{proof}
If all partitions are trivial, introduce a common auxiliary Heisenberg factor with one
block so that the transitive sets have degree at least three. Let $G$ and $G/H_i$ be the
solvable group and its transitive sets from the proof of Theorem~\ref{th:main}. Write
$K^{\rm n}$ for the normal closure of $K/\Q$ and choose $b$ with $2^b>[K^{\rm n}:\Q]$.
Realize the solvable group $G^b$ locally cyclically over $\Q$ as above.

Its coordinate extensions are jointly linearly disjoint. If each had a nontrivial
intersection with $K^{\rm n}$, their intersections would generate a subextension of
$K^{\rm n}$ of degree at least $2^b$. Choose a coordinate extension $M$ disjoint from
$K^{\rm n}$ and an imaginary quadratic field $E$ disjoint from $MK^{\rm n}$. Now
$\operatorname{Gal}(MEK/K)=G\times C_2$. For $L_i=M^{H_i}$ the fields $L_i E$ are totally
imaginary of one degree $n$.

Their algebras over each $\Q_p$ agree because those of $L_i$ agree and we tensor with
$E\otimes\Q_p$; passing to maximal orders preserves these local isomorphisms. Their
permutation modules over $K$ are the original ones tensored externally with the regular
module of $C_2$. At every $\ell$ their isomorphism partition persists: original
intertwiners tensor with the identity, and restricting an isomorphism to $G\times1$ would
identify two copies of the first module with two copies of the second. Krull--Schmidt
cancels the multiplicity, also for $\ell=2$.

Let $Y_i$ be the canonical cubic for $\OO_{L_i E}$ base changed from $\Z$ to $\OO_K$, and
take $k=2n-3$. Its real locus is contractible at every real place: the omitted centre has
no real points, so its affine-space bundle lies over all of $\mathbb R^{n-1}$. Its only
positive geometric cohomology is the stated permutation module, with the common Tate
twist, in degree $k$. Choose the quaternion cubics $Q_a/\OO_K$ as in the preceding
paragraph, increasing their common number of zero coordinates until their centres have
complex codimension $h$ with $2h-2\ge k$. The centres in characteristic zero are smooth
disjoint unions. Purity for their complements in affine space and affine-bundle invariance
imply $H^j(Q_{a,\overline K},\F_\ell)=0$ for $0<j\le k$.

Set $X_{i,a,e}=Y_i\times Q_a\times U_e$, with the marking of $U_e$. Below $k$, K\"unneth
leaves precisely the cohomology of the common generic variety $V=(U_e)_K$. In degree $k$
it gives the direct sum of $H^k(V_{\overline K},\F_\ell)$ and the twisted permutation
module. Cancel the shared finite-dimensional summand as in
Corollary~\ref{cor:independent}. Each $U_e(K_v)$ is real affine space at the real places,
so the two contractible factors leave the entire quaternion homotopy type intact.

Taking Moore spaces as quaternion inputs gives the displayed homology prescription. Both
cubic factors have integral points, and both are of the form in
Proposition~\ref{prop:product}. Applying it twice shows that full descent only tests
$U_e$. The cubic factors are scheme-isomorphic over the full finite integral adeles across
their respective indices; use the local comparisons of $U_e$ on the last factor.

At the archimedean places the whole product survives the local condition in the computed
integral descent formula. All factors have one complex algebraic isomorphism type within
their respective families. For finite $S$ base change both cubics and use the $S$-integer
form of the integral-image theorem, whose finite-place formula still tests the last factor
at the places in $S$.
\end{proof}

\section{Combining both centres in one cubic}
\begin{corollary}\label{cor:singlecubic}
For every number field $K$ the coefficient-prime partitions and the real homology in
Corollary~\ref{cor:triple} occur on smooth affine cubic hypersurfaces $C_{i,a}/\OO_K$. All
are isomorphic over $\widehat{\OO}_K$ and, after fixing an embedding, over $\mathbb C$.
For fixed $a$ they are isomorphic at each real place. Their entire graded geometric
\'etale cohomology rings with $\F_\ell$ or $\Z_\ell$ coefficients, with $G_K$-action, are
isomorphic exactly within the prescribed $\ell$-blocks, independently of the real labels.

In their first positive geometric cohomological degree $k'$, the mod-$\ell$ Galois modules
agree exactly for indices in the same prescribed $\ell$-block, independently of $a$. In
one common degree $D'$ the entire real homology is the chosen $A_{a,v}$ at each real place
$v$. For fixed $i$ the integral models with the Moore space inputs become isomorphic over
$\OO_L$ for a finite extension $L/K$ precisely when the assigned groups agree at each real
place admitting a real extension to $L$.

The more general real homotopy formula in Corollary~\ref{cor:triple} holds with a further
common suspension. All geometric fibres are rational and factorial. The cubics satisfy
strong approximation away from infinity and $C_{i,a}(\OO_K)\to C_{i,a}(\OO_K/\mathfrak a)$
is surjective for every nonzero ideal. All three prescriptions of
Corollary~\ref{cor:triple} therefore occur on principal opens in affine cylinders over
single cubic hypersurfaces, also over $\OO_{K,S}$ for finite $S$.
\end{corollary}
\begin{proof}
Use the totally imaginary Artin fields of the preceding construction.
Write $J_i$ for their multiplication-table ideals in an affine space $P$,
and $I_a$ for the quaternion centre ideals in an independent affine
space $B$. In $I_a$ retain the equation $Ds-1=0$ that inverts the common integer $D$ and
the zero-coordinate
equations used to choose its codimension. Thus $V_i=P-V(J_i)$ and
$W_a=B-V(I_a)$ are the bases of the original affine bundles. Increase
the quaternion codimension until $W_a(\mathbb C)$ is $k$-connected,
where $N=\dim P$, $k=2N-1$. This gives $V_i(K_v)=P(K_v)$ at every real place $v$.

In $P\times B$ form the product ideal $J_i I_a$, generated by the
pairwise products of the two rows; its open complement is precisely
$O_{i,a}=V_i\times W_a$. Compute these generators by finite
multiplication circuits over $\OO_K$. At each multiplication $LM$ use
three fresh variables and include $u-L,v-M,uv-t$ in the row, with
affine outputs for the generators. Pad by independent zero-coordinate
entries and zero rows to common lengths: $h\ge2$ new coordinates and
$b$ entries. For this row $f$ put
$C_{i,a}=\{w\cdot f=1\}\times\A^b$. This is a single cubic whose
cubic monomials have pairwise disjoint variables. The triangular
gate-error automorphism and elementary changes of multipliers put the
row into the original generators and the $h$ coordinate functions.
Thus $C_{i,a}$ is an affine-space bundle over the complement of
$Z_{i,a}\times0$ in $P\times B\times\A^h$, where
$Z_{i,a}=V(J_i I_a)$. Unital algebra isomorphisms act affinely on $P$.
On $B$ the quaternion construction supplies ambient polynomial
automorphisms comparing its guarded ideals over $\widehat{\OO}_K$ and
$\mathbb C$, and the identity suffices over $\mathbb R$ for fixed $a$.
Their products therefore identify the new ideals. For any two
length-$b$ generating rows $f,g$ of a common ideal the stabilized rows
$(f,0),(0,g)$ are elementarily equivalent through $(f,g)$, proving the
stated scheme isomorphisms. The affine-bundle charts give smoothness
and rationality; Chow localization on the affine ambient space and
affine-bundle invariance give factoriality on geometric fibres (the class group of the
total scheme is that of $\OO_K$). After gate straightening two of the independent
coordinate
entries and their multipliers are free split pairs, so the
Chinese-remainder approximation proof for the quaternion cubic applies
verbatim, including integral lifts.

Over $\mathbb R$ cover the new complement by
$O_{i,a}(\mathbb R)\times\mathbb R^h$ and
$(P\times B)(\mathbb R)\times(\mathbb R^h-0)$. Its homotopy pushout
is the join $O_{i,a}(\mathbb R)*S^{h-1}$. Since $V_i(\mathbb R)$ is
contractible, $C_{i,a}(\mathbb R)\simeq\Sigma^hW_a(\mathbb R)$.
In particular the previous $D$ gives $D'=D+h$.

For clarity the corresponding geometric ordinary \'etale cohomology
shift is $2h$ with a Tate twist. Over any field of characteristic
different from $\ell$, write $A=P\times B$, $Z=Z_{i,a}$ after base
change. Purity for the smooth coordinate inclusion
$A\times0\hookrightarrow A\times\A^h$, followed by sections with
support in $Z$, gives
\[
 R\Gamma_{Z\times0}((A\times\A^h)_{\bar K_0},\F_\ell)
 \simeq R\Gamma_Z(A_{\bar K_0},\F_\ell)(-h)[-2h]
\]
for base field $K_0$. This uses no regularity of $Z$. The two
localization sequences for complements in affine space now identify
$\widetilde H^t(C_{i,a,\bar K_0},\F_\ell)$ with
$\widetilde H^{t-2h}(O_{i,a,\bar K_0},\F_\ell)(-h)$, functorially
with Galois action. Here negative groups vanish and reduced degree
zero is the cokernel of the constants. Over our number field $K$, K\"unneth and our
connectivity choice show that $k'=k+2h$ is the first positive degree
and its module is $\F_\ell[S_i](-N-h)$ for the Artin embedding set
$S_i$. The common twist preserves exactly the desired equivalence
relations, including when $a$ varies.

To obtain the assertion in every degree, observe that over the number field $K$ the
quaternion centre is the disjoint union of smooth equicodimensional
$X_j\times\{q_u=\delta_{a,j}\}$. At each $j$, scalar multiplication
by $\sqrt{\delta_{b,j}/\delta_{a,j}}$ identifies the two quadric
levels geometrically. Galois conjugates of this isomorphism differ
by $\pm I$ on the quadric. Since $4u$ is even, $-I$ lies in the
connected group $\mathrm{SO}_{4u}(\mathbb C)$, so its action on
$X_j(\mathbb C)\times\{q_u=\delta_{b,j}\}(\mathbb C)$ is homotopic
to the identity. Comparison therefore makes these induced
cohomology isomorphisms Galois-equivariant, including with
$\Z_\ell$ coefficients. Purity on each smooth component and
localization in the affine space $B$ show that all
$H^*(W_{a,\overline K})$ agree degreewise as Galois modules.
The geometric Artin complement has free integral cohomology;
the natural K\"unneth map for its product with $W_a$ is thus an
isomorphism also over $\Z_\ell$. Formula~\eqref{eq:pur} and the
coordinate purity shift give the full graded-module comparison for
$C_{i,a}$. Finally $C_{i,a}(\mathbb C)\simeq
O_{i,a}(\mathbb C)*S^{2h-1}$ by the same open cover. Hence all
products of positive-degree classes vanish, and the module comparison
extends to its graded cohomology ring.

On the principal opens $C_{i,a}\times U_e$ the multiplicative
K\"unneth formula with $\F_\ell$ coefficients yields the same
isomorphisms of graded Galois cohomology rings within each block,
and cancellation in the distinguished degree rules out every
cross-block isomorphism.
For a fixed $i$ and prescribed groups, the quaternion centre comparison over $\OO_L$ for
matching surviving real labels transports the product ideal as above, while the real group
obstructs an isomorphism whenever the labels differ at a surviving real place. Choose one
Moore input for each group isomorphism type.

Finally $C_{i,a}\times U_e$ is a principal open in the corresponding
cubic times affine space. As $U_e(\mathbb R)$ is contractible and
$C_{i,a}(\OO_K)$ is nonempty, the real group and marked integral image
have the required values. In degree $k'$ the common geometric
$H^{k'}(U_{e,\overline K},\F_\ell)$ cancels by Krull--Schmidt as in
Corollary~\ref{cor:independent}. Proposition~\ref{prop:product}
pulls back the full descent condition from $U_e$.
\end{proof}

\begin{example}
Two scalar generators already illustrate the product ideal construction.
The following eight-variable cubic has integral coefficients.
\[
              (u-x^2+y)a+(v-z^2-1)b+uvw=1 .
\]
Putting $f=x^2-y$ and $g=z^2+1$, the two error variables are $u-f$ and $v-g$. The
multiplier changes $a\mapsto a+wv$ and $b\mapsto b+wf$ straighten this cubic to the row
$(u-f,v-g,fg)$. Indeed $uv=fg+v(u-f)+f(v-g)$, and subtracting the same two
terms gives the inverse change over $\Z$.
\end{example}

The integral-image assertion uses the principal open. With two free error coordinates the
cubic itself has a section over its original affine base, obtained by taking one error and
its multiplier equal to one and all other multipliers zero. A single cubic equation
realizing a noncomputable integral image by coordinate projection on the whole
hypersurface would imply undecidability for single cubic equations by specializing the
target.

\par\Needspace{8\baselineskip}
\begin{question}[Three independent prescriptions on one cubic]\label{q:threecontrols}
Over $\Z$, can the cubics of Corollary~\ref{cor:singlecubic}
also have an ambient coordinate whose integral image is an
independently prescribed computably enumerable subset of $\Z$,
while their isomorphisms over $\widehat\Z$ preserve that
coordinate? Keep the coefficient-prime partitions, the real
homology labels and the common complex variety. In
Corollary~\ref{cor:triple} the integral images are controlled
by passage to an open subset of a product.
\end{question}


\begin{thebibliography}{99}
\raggedright
\bibitem{ABHS} L. Alpöge, M. Bhargava, W. Ho and A. Shnidman,
\emph{Rank stability in quadratic extensions and Hilbert's tenth problem for the ring of integers of a number field},
Invent. Math. 243 (2026), 1129--1139. \href{https://doi.org/10.1007/s00222-025-01392-3}{doi:10.1007/s00222-025-01392-3}.
\bibitem{Sh} A. Shlapentokh, \emph{Elliptic curves retaining their rank in finite extensions and Hilbert's tenth problem for rings of algebraic numbers},
\href{https://myweb.ecu.edu/shlapentokha/number/9-1.pdf}{Proposition~2.1}.
\bibitem{Web} B. Webster, \emph{Small linearly equivalent $G$-sets and a construction of Beaulieu}, J. Algebra 317 (2007), 306--323. \href{https://doi.org/10.1016/j.jalgebra.2007.07.007}{Article}.
\bibitem{McR} D. B. McReynolds, \emph{Isospectral locally symmetric manifolds}, Section 2. \href{https://arxiv.org/abs/math/0606540}{Preprint}.
\bibitem{KK} K.-S. Kim and J. K\"onig, \emph{On Galois extensions with prescribed decomposition groups}, J. Number Theory 220 (2021), 266--294, Section 5. \href{https://doi.org/10.1016/j.jnt.2020.06.010}{Article}.
\bibitem{NSW} J. Neukirch, A. Schmidt and K. Wingberg, \emph{Cohomology of Number Fields}, second edition, Springer, 2008, Chapter IX, Section 6.
\bibitem{Pra} D. Prasad, \emph{A refined notion of arithmetically equivalent number fields, and curves with isomorphic Jacobians}, Adv. Math. 312 (2017). \href{https://arxiv.org/abs/1409.3173}{Preprint}.
\bibitem{Suth} A. V. Sutherland, \emph{Stronger arithmetic equivalence}, Discrete Analysis, 2021. \href{https://arxiv.org/abs/2104.01956}{Preprint}.
\bibitem{VoevCancel} V. Voevodsky, \emph{Cancellation theorem},
\href{https://arxiv.org/abs/math/0202012}{arXiv:math/0202012}.
\bibitem{Serre} J.-P. Serre, \emph{Local Fields}, Chapter VI, conductor of a permutation representation, Springer, 1979.
\bibitem{CK} J. S. Calcut and H. C. King, \emph{Noncompact codimension-1 real algebraic manifolds}, Michigan Math. J. 52 (2004), 361--373. \href{https://isis2.cc.oberlin.edu/faculty/jcalcut/algint.pdf}{Article}.
\bibitem{Voight} J. Voight, \emph{Quaternion algebras}, Springer, 2021, Thms. 14.7.4 and 28.5.3. \href{https://jvoight.github.io/quat-book.pdf}{Author text}.
\bibitem{DFM} A. Dubouloz, G. Freudenburg and L. Moser-Jauslin, \emph{Algebraic vector bundles on the 2-sphere and smooth rational varieties with infinitely many real forms}. \href{https://arxiv.org/abs/1807.05885}{Preprint}.
\bibitem{Bot} A. Bot, \emph{A smooth complex rational affine surface with uncountably many real forms}. \href{https://arxiv.org/abs/2105.08044}{Preprint}.
\end{thebibliography}
\end{document}